\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\F}{\mathcal F}
\newcommand{\G}{\mathcal G}

\author{Christopher D. Long}
\date{23 December 2026}
\newcommand{\T}{\mathcal T}
\newcommand{\B}{\mathcal B}
\newcommand{\row}[1]{\texttt{#1}}
\newcommand{\one}{\mathbf 1}
\title{Frankl-complete triple systems and\\sharp marked frequencies}
\hypersetup{pdftitle={Frankl-complete triple systems and sharp marked frequencies},pdfauthor={Christopher D. Long}}
\begin{document}
\maketitle
\begin{abstract}
We determine the infimum of the largest frequency on the support of a prescribed collection of triples over all finite union-closed extensions. A collection fails to be Frankl-complete precisely when each connected component is one of seven paths. For each path we give a sharp rational bound, prove strictness in every finite extension and construct extensions approaching the bound. The classification also gives an affirmative answer to Morris's restricted weight test for families generated by triples. The proof uses exact integer certificates and an enumeration of connected extensions by one triple.
\end{abstract}

\section{The classification}

Let $\T$ be a finite nonempty collection of distinct three-element sets.
An \emph{extension} is a finite family $\F$ of distinct finite sets
closed under pairwise union and containing every triple in $\T$.
We call the points in $V=\bigcup\T$ marked. Other points may occur freely.
Write $d_i(\F)$ for the number of sets containing $i$ and put
\[
 \alpha(\T)=\inf_{\F\supseteq\T}\ \max_{i\in V}d_i(\F)/|\F|,
\]
where the infimum is over extensions. Count the empty set if present.
The cube $2^V$ shows $\alpha(\T)\le 1/2$. Equality means that $\T$ is
\emph{Frankl-complete} (FC). A point outside $V$ can be very frequent
even when every marked point is below half.

Join two triples when they meet, and label the edge by the size of the
intersection. Components refer to this graph. In a path $P_j$ on $j$
triples all edges have label one. In $D_j$ one end edge has label two
and all remaining edges have label one. These descriptions specify
the triples up to relabelling because non-neighbours are disjoint.

\begin{theorem}\label{main}
A triple system is non-FC if and only if every component is one of the
seven paths in Table~\ref{paths}. In that case $\alpha(\T)$ is the
largest of the tabulated component values and every finite extension
has maximum marked frequency strictly above $\alpha(\T)$.
There are exactly seventeen inclusion-minimal FC systems up to
relabelling, each with at most five triples on at most eleven points.
\end{theorem}

\begin{table}[ht]
\centering
\caption{The connected non-FC systems. Each digit denotes one point.
The last two columns certify failure of the test in Section~\ref{test}.}
\label{paths}
\small
\begin{tabular}{@{}llcl r@{}}
\toprule
Type & Triples & $\alpha$ & $\lambda$ & $\delta$\\
\midrule
$P_1$ & \row{123} & $4/9$ & 1,1,1 & 1\\
$P_2$ & \row{123 345} & $23/47$ & 1,1,2,1,1 & 2\\
$P_3$ & \row{123 345 567} & $233/469$ & 12,12,28,15,28,12,12 & 48\\
$P_4$ & \row{123 345 567 789} & $1093/2189$ & 36,36,92,51,108,51,92,36,36 & 192\\
$D_2$ & \row{123 124} & $27/55$ & 5,5,2,2 & 2\\
$D_3$ & \row{123 124 356} & $278/559$ & 84,84,64,30,27,27 & 48\\
$D_4$ & \row{123 124 356 678} & $2171/4345$ & 240,240,208,81,96,172,66,66 & 96\\
\bottomrule
\end{tabular}
\end{table}

For example, four triples meeting successively in single points can
all lie on points of frequency below half. The best lower bound on
the largest of the nine frequencies is $1093/2189$. Appending a fifth
triple in the same fashion forces some marked point to reach half.

\paragraph{Related work.}
Morris \cite{morris} conjectured the threshold
$\lfloor n/2\rfloor+1$ for triples on $n$ points, proved by
Pulaj \cite[Corollary~12]{three} for $n\ge4$. We distinguish systems
of the same size, including those below this threshold.
The linear case also admits a recognition criterion by pair loads
\cite{linear}. The seventeen patterns in our earlier notes \cite{archive}
also occur in work on uniform thresholds \cite{faviel,leading}.
Here we use them to determine the full range of marked infima.

The single-triple value goes back to W\'ojcik, as recorded by
Balla \cite[Theorem~1 and subsequent discussion]{balla}.
Blok \cite{blok} gave the two-point overlap bound and weights.
Project Zeta \cite{zeta} gives both two-triple infima, including
strictness and constructions. We include these three cases to give
one certificate format for all seven paths.

\section{Fibre tests and extensions}\label{test}

Let $\G$ be the family of unions of subcollections of $\T$, including
$\varnothing$. A \emph{test} is a union-closed family $H\subseteq 2^V$
stable under adjoining any $g\in\G$ by union. For each exterior trace $K$
of an extension $\F$, its fibre $H_K=\{A\subseteq V:A\cup K\in\F\}$
is a test. For nonnegative weights $w_i$ of positive sum $W$, write
$w(A)=\sum_{i\in A}w_i$. For any real $t$,
\begin{equation}\label{weight}
 \sum_K\sum_{A\in H_K}(w(A)-t)=\sum_{i\in V}w_i d_i(\F)-t|\F|.
\end{equation}
Nonnegativity on every test gives a marked frequency at least $t/W$.
At $t=W/2$ this is the sufficient half of Poonen's criterion
\cite{poonen}. One can apply it on a subsystem by treating all other
points as exterior.

\begin{lemma}\label{tag}
For any list $H_1,\ldots,H_s$ of nonempty tests there are extensions
containing $\varnothing$ whose frequencies tend simultaneously to
$\sum_j d_i(H_j)/\sum_j |H_j|$ for all $i\in V$.
\end{lemma}
\begin{proof}
Repeat the list $L$ times with $Ls\ge2$ and index the entries by a
set $J$ of new points. At exterior trace $\varnothing$ use $\G$, at
trace $J$ use $2^V$, and at $J\setminus\{j\}$ use the test for entry
$j$. No other traces occur. Two different traces of the third kind unite
to $J$. Joining with $\G$ preserves each test. This proves closure,
and distinct traces separate repeated tests. The two fixed fibres have
bounded size as $L\to\infty$, giving the claim.
\end{proof}

For $i\in V$ use the special tests
\[
 \B_i=\{A\cup g:A\subseteq V\setminus\{i\},\ g\in\G\},
 \qquad Q_{ij}=2d_j(\B_i)-|\B_i| .
\]
A set belongs to $\B_i$ if it omits $i$ or contains a triple through $i$.

\begin{proposition}\label{morris}
A triple system is FC precisely when there is a nonzero integer vector
$w\ge0$ with $Qw\ge0$.
\end{proposition}

This is the triple-generated case of the question of Morris stated in
\cite[Question~2]{cut}. Pulaj \cite[Corollary~6]{cut} showed that the
criterion fails in general. The conclusion concerns existence of weights.
It does not require each feasible vector to work for all tests.

For each system in Table~\ref{paths}, direct counting gives
\begin{equation}\label{neg}
 \lambda^{\mathsf T}Q=-\delta\one^{\mathsf T}.
\end{equation}
For example, for $D_2$ the rows are
$(-5,3,1,1),(3,-5,1,1),(2,2,-6,0),(2,2,0,-6)$.
Taking $\lambda_i$ copies of $\B_i$ in Lemma~\ref{tag} proves
non-completeness. For disjoint components the matrix is block diagonal,
each block scaled by $2^{|V|-|V_{\rm comp}|}$, since coordinates outside
the relevant component are free. Thus \eqref{neg} excludes a nonzero
feasible vector for any union of the seven paths. Such unions are
non-FC by taking Cartesian products of witnessing extensions on disjoint
grounds. Each factor contains $\varnothing$, so each individual triple
survives. Frequencies in each factor are preserved.

\section{The positive witnesses}\label{witness}

Write $h_a=\one_{\{a\in H\}}$ for a test $H$. Say $a$ forces $z$ if
$a\cup g=z$ for some $g\in\G$. Suppose $X$ is a nonempty collection of
distinct sets each forcing $z$, and every two different members of $X$
have union $b$. Then
\begin{equation}\label{linear}
 L(z,b,X)=h_z+(|X|-1)h_b-\sum_{a\in X}h_a\ge0 .
\end{equation}
Indeed, one present member forces $z$, and two also force $b$.
For $|X|=1$ the choice of $b$ is immaterial.
This extends the common-union constraint in Ko\v{n}a\v{r}\'ik
\cite[Observation~2.4.3]{kon}. For instance, in system M2 the sets
$34,135,145$ all force $12345$, and any two have union $1345$.
Thus $h_{12345}+2h_{1345}\ge h_{34}+h_{135}+h_{145}$.

\begin{table}[ht]
\centering\small
\caption{Minimal FC systems. Letters \row{a} and \row{b} denote points
10 and 11. Each identifier names a certificate in the source archive.}
\label{positive}
\begin{tabular}{@{}lll r@{}}
\toprule
ID & Triples & Weights in point order & Rows\\
\midrule
M1 & \row{123 124 134} & 3,2,2,2 & 6 \\
M2 & \row{123 124 125} & 3,3,2,2,2 & 5 \\
M3 & \row{123 134 145} & 5,3,4,4,3 & 17 \\
M4 & \row{123 134 156} & 18,9,14,9,9,9 & 29 \\
M5 & \row{123 145 167} & 2,1,1,1,1,1,1 & 12 \\
T1 & \row{123 124 345} & 2,2,2,2,1 & 15 \\
T2 & \row{123 345 156} & 2,1,2,1,2,1 & 14 \\
\midrule
X & \row{127 348 569 789} & 1,1,1,1,1,1,2,2,2 & 31 \\
D & \row{125 346 578 678} & 1,1,1,1,2,2,2,2 & 37 \\
E & \row{123 124 356 567} & 3,3,4,2,3,3,2 & 28 \\
4 & \row{135 237 458 678} & 1,1,2,1,2,1,2,2 & 40 \\
E1 & \row{123 124 356 467} & 2,2,2,2,1,2,1 & 44 \\
E2 & \row{123 124 356 456} & 2,2,2,2,2,2 & 11 \\
\midrule
P & \row{123 345 567 789 9ab} & 2,2,4,3,5,3,5,3,4,2,2 & 570 \\
Z & \row{123 124 356 678 79a} & 6,6,8,4,5,7,5,4,2,2 & 546 \\
Y & \row{124 346 578 678 129} & 2,2,2,3,1,3,2,2,1 & 136 \\
C & \row{123 345 567 789 19a} & 2,1,2,1,2,1,2,1,2,1 & 123 \\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}\label{fc}
Every system in Table~\ref{positive} is FC.
\end{lemma}
\begin{proof}
For each system the certificate gives permutations $\Pi$ preserving
the triples, a positive integer $d$ and rows $(m_r,z_r,b_r,X_r)$ with
positive integer $m_r$. They give the identity
\begin{equation}\label{cert}
 \sum_{\pi\in\Pi}\sum_r m_r L(\pi z_r,\pi b_r,\pi X_r)
 =d|\Pi|\sum_{a\subseteq V}(2w(a)-W)h_a .
\end{equation}
The verification constructs $\G$ by successively adjoining each triple
to all unions already formed, starting from $\varnothing$. For each row
it checks the force and pair conditions of \eqref{linear}. It expands
the left side under the listed permutations and compares the coefficient
of each $h_a$ with the right side. No symmetry of $H$ is used.
There are 1,664 stored rows, 13,004 after expansion, and 6,320
coefficient comparisons. The replay instructions are in
Section~\ref{replay}. Equations \eqref{weight}, \eqref{linear} and \eqref{cert} give the claim.
\end{proof}

\paragraph{Exhausting the connected systems.}
Order the triples of a connected component so that every triple
after the first meets the union of its predecessors. As long as the
component built so far has a type in Table~\ref{paths} on $n$ points,
its next triple uses at most two new points. Test all triples on
$[n+2]$ except those already present. To recognize isomorphism, order
the triples, encode each point by its column of incidences, sort the
multiset of columns and take the least result over all orders.
Equality of these data gives a bijection of points matching the
columns in suitable orders, and the converse is immediate.

For each extension, first test membership in Table~\ref{paths}.
Otherwise check its subcollections of three to five triples against
Table~\ref{positive}. The counts in the order of Table~\ref{paths} are
\[
\begin{array}{lrrrrrrr}
\toprule
 & P_1&P_2&P_3&P_4&D_2&D_3&D_4\\
\midrule
\text{Still on the path list}&9&8&8&0&2&2&0\\
\text{Contains a positive witness}&0&25&73&161&16&51&116\\
\bottomrule
\end{array}
\]
These account for all 471 choices. The same check finds that deleting
any triple of any positive witness leaves only components from
Table~\ref{paths}. Hence the witnesses are minimal, and the system P
attains both size bounds of Theorem~\ref{main}.

This proves the classification. It also proves Proposition~\ref{morris}.
In the FC case extend the witness weights by zero. Applying
\eqref{weight} on its support to each $\B_i$ gives $Qw\ge0$,
since every $\B_i$ contains every prescribed triple. The opposite case
was excluded by \eqref{neg}.

\section{Sharp values on the paths}

\begin{table}[ht]
\centering\small
\caption{Weights and thresholds for the lower bounds. The ratio
$t/W$ gives the entry in Table~\ref{paths}.}
\label{lower}
\begin{tabular}{@{}llrr@{}}
\toprule
Type & Weights in point order & $t$ & Rows\\\midrule
$P_1$ & 3,3,3 & 4 & 6 \\
$P_2$ & 25,25,41,25,25 & 69 & 16 \\
$P_3$ & 102,102,195,140,195,102,102 & 466 & 106 \\
$P_4$ & 164,164,328,244,389,244,328,164,164 & 1093 & 663 \\
$D_2$ & 31,31,24,24 & 54 & 19 \\
$D_3$ & 111,111,127,74,68,68 & 278 & 66 \\
$D_4$ & 630,630,819,420,502,672,336,336 & 2171 & 380 \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Lower bounds.}
For each path we certify a weighted inequality for every test using
Table~\ref{lower}. A row $(m,x,k,P,Q')$ has a positive integer
multiplier $m$, a subset $x$, a flag $k\in\{0,1,2\}$ and two lists
of subsets. It represents
\[
 R(h)=u\left(\sum_{a\in P}h_a-\sum_{b\in Q'}h_b\right),\qquad
 u=\begin{cases}h_x& k=0,1,\\ 1-h_x& k=2.\end{cases}
\]
We count repeated list entries with multiplicity. The factor permits
the following finite verification of $R(h)\ge0$. For each sublist of
$Q'$ take its nonempty unions, including $x$ as an additional generator
when $k=0$. Adjoin all $g\in\G$ to the resulting unions. Check that
the number of entries of $P$ forced in this way is at least the length
of the selected sublist. Indeed, when $u=1$, take precisely the entries
of $Q'$ present in $H$. All forced entries must be in $H$.
For $u=0$ the row vanishes.

Use $h_a h_b=h_a$ whenever $a$ forces $b$, including $a=b$.
With $\pi R$ denoting relabelling of all indices, the certificates give
\begin{equation}\label{quad}
 \sum_{\pi\in\Pi}\sum_r m_r(\pi R_r)(h)
 =d|\Pi|\sum_{a\subseteq V}(w(a)-t)h_a .
\end{equation}
Here $d$ is a positive integer and each permutation preserves the
triple system. The verifier checks all reduced linear coefficients and
cancellation of every remaining quadratic coefficient. The 1,256 rows
expand to 8,176. Summing over fibres in \eqref{weight} gives the bound.

If a marked singleton occurs in $\F$, adjoining it injects rows
omitting its point into rows containing that point, giving at least
half. Otherwise the fibre at empty exterior trace contains all nonempty
unions of triples and no singleton. In each certificate at least one
row has $u=1$ forced by these facts and more guaranteed positive terms
than possible negative terms. The check counts nonempty unions of
triples in $P$ and all nonsingletons, including the empty set, in $Q'$.
These counts are unchanged by the listed permutations. Thus
\eqref{quad} is strictly positive on this fibre and every finite
extension strictly exceeds $t/W$ in some marked coordinate.

\paragraph{Matching constructions.}
For a mask $b$ on $V$, put
\[
 H(b)=\{A\cup g:A\subseteq V\setminus b,\ g\in\G\}.
\]
This is a test. Bit zero encodes point one, and masks are written in
decimal. The pairs $(b,m_b)$ in Table~\ref{upper} satisfy
\begin{equation}\label{match}
 W\sum_b m_b d_i(H(b))=t\sum_b m_b|H(b)|\qquad(i\in V).
\end{equation}
To check this, enumerate subsets avoiding $b$, unite each with each
element of $\G$ and discard duplicates before counting. Lemma~\ref{tag}
with $m_b$ copies gives the upper bound for each path. For several
components take the product of the constructions on disjoint grounds.
The frequencies on each component converge to its value. Conversely
a component of largest value supplies the strict lower bound by itself.
This finishes the proof of Theorem~\ref{main}.

\begin{table}[ht]
\centering\small
\caption{Masks and multiplicities for the limiting extensions.}
\label{upper}
\begin{tabular}{@{}ll@{}}
\toprule
Type & Pairs $(b,m_b)$\\\midrule
$P_1$ & $(6,1),(5,1),(3,1)$\\
$P_2$ & $(24,1),(4,1),(3,1)$\\
$P_3$ & $(16,28),(8,15),(4,28),(99,64)$\\
$P_4$ & $(64,1252),(32,1173),(16,2484),(8,1173),(4,1252),(388,2304),(67,2304)$\\
$D_2$ & $(8,1),(4,1),(3,5)$\\
$D_3$ & $(48,1),(56,20),(4,16),(3,42)$\\
$D_4$ & $(32,6020),(16,525),(24,4536),(4,7280),(3,10200),(131,5280),(67,5280)$\\
\bottomrule
\end{tabular}
\end{table}

\newpage
\section{Verification and provenance}\label{replay}

From the source directory run these commands with standard Python
3.10 or later and assertions enabled.
\begin{verbatim}
cd anc
python3 -B verify.py && python3 -B check_expanded.py
python3 -B verify_sharp.py && python3 -B check_sharp_expanded.py
python3 -B sharp_upper.py
\end{verbatim}
The first pair checks \eqref{cert} from \texttt{certificates/},
including a separate expansion. The first program also checks negative
balances, minimality and the extension counts. The second pair checks
\eqref{quad} from \texttt{sharp/} by conditional forcing and by sublist
enumeration with strictness. The last checks \eqref{match}. All checks
use integers and exact fractions.

This paper develops the classification and marked-frequency results
of \cite{archive}. Christopher D. Long directed the research. OpenAI
ChatGPT and Codex assisted with the mathematics, verification and
writing. The text is primarily AI-generated.

\end{document}